\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx,enumitem,longtable,multirow,float,etoolbox,aliascnt}
\usepackage[dvipsnames,table]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing,patterns,matrix,backgrounds}
\usepackage{xurl}
\usepackage{caption}
\usepackage{placeins}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\theoremstyle{plain}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{definition}

\newtheorem{research}{Question}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\newcounter{argumentindex}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}\stepcounter{argumentindex}\label{argument:\arabic{argumentindex}}}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}

\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\cF}{\mathcal F}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\Ber}{Ber}
\DeclareMathOperator{\cw}{cw}

\hypersetup{pdftitle={Carving width determines approximate tree tensor complexity of Ising laws},pdfauthor={Eren Ercan}}
\title[Ising tensors]{Carving width determines approximate tree tensor complexity of Ising laws}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
For bounded-degree Ising models with interaction magnitudes bounded above and away from zero and with bounded fields, we characterize the minimum tree tensor bond dimension at small fixed total-variation error. Its logarithm is comparable to the carving width of the interaction graph, uniformly in graph size, at every finite temperature and for either sign of the interactions. The lower bound permits real or complex tensors whose contraction is a probability law; the upper bound uses nonnegative tensors.
\end{abstract}
\maketitle
\tableofcontents
\begin{table}[ht]
\centering\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.30\textwidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.19\textwidth}@{}}
\toprule
Result & Scope and conclusion & Location\\\midrule
Optimal tree bonds & Signed bounded interactions and fields; logarithmic bond dimension comparable to carving width at fixed accuracy & Theorem~\ref{thm:carving}\\
Arbitrary network topology & Carving width bounds the product of treewidth and logarithmic bond dimension & Theorem~\ref{thm:treewidth}\\
Block products & Anisotropic spectral condition determines the entropy optimum and quantitative stability & Theorem~\ref{thm:block-variational}\\
Positive cut mixtures & Explicit lower bounds in both relative-entropy directions in their stated temperature ranges & Theorem~\ref{thm:cut}\\
Likelihood and smoothing & Validated lower partition bounds and conditional variance control of smoothing loss & Theorem~\ref{thm:validation}; Proposition~\ref{prop:smoothing}\\\bottomrule
\end{tabularx}
\caption{Principal results. The tree theorem allows every topology with the
observed spins as leaves. Positivity enters the mixture bounds for relative entropy.}
\label{tab:entropy-results}
\end{table}
\FloatBarrier

\section{Ising laws and tree representations}\label{sec:tree-main}
Let $G=(V,E)$ be a finite simple graph, with $d=|V|\ge2$ and maximum degree
at most $\Delta\ge1$. We study
\begin{equation}\label{eq:general-ising}
 \mu(x)=\frac1Z\exp\!\left(\sum_{ij\in E}J_{ij}x_ix_j+
                  \sum_{i\in V}h_ix_i\right),\qquad x\in\{-1,1\}^V,
\end{equation}
under the uniform bounds
\begin{equation}\label{eq:bounded-couplings}
 0<j_0\le |J_{ij}|\le j_1<\infty,\qquad |h_i|\le H.
\end{equation}
All logarithms are natural. For probability laws on a finite set, write
$\TV(\rho,\nu)=\frac12\sum_x|\rho(x)-\nu(x)|$ and
$D(\rho\Vert\nu)=\sum_x\rho(x)\log(\rho(x)/\nu(x))$, with the usual
infinite value when absolute continuity fails. Mutual information is
$I_\rho(X_A;X_B)=D(\rho_{A,B}\Vert\rho_A\otimes\rho_B)$, and
$h_2(t)=-t\log t-(1-t)\log(1-t)$ with continuous endpoint values.

A \emph{carving tree} is a tree with leaves bijectively labelled by $V$
and all internal vertices of degree three. Deleting an edge $e$ gives
a partition $A_e\sqcup B_e=V$. Its width and the carving width of $G$ are
\begin{equation}\label{eq:carving-definition}
 w_G(T)=\max_{e\in E(T)}|E_G(A_e,B_e)|,
 \qquad \cw(G)=\min_T w_G(T).
\end{equation}
This is the graph parameter of Seymour and Thomas~\cite{ST1994}.
A tree tensor representation has one observed binary index at each leaf
and a hidden index of dimension $D_e$ on each edge. Contracting all hidden
indices gives its probability mass function. The tensors themselves may
be complex, real, or nonnegative. Let $B^\mathbb C_\epsilon(\mu)$,
$B^\mathbb R_\epsilon(\mu)$ and $B^+_\epsilon(\mu)$ be the respective
minimum values of $\max_eD_e$, over all carving trees and all probability
outputs within total variation $\epsilon$ of $\mu$. Degree-two vertices
can be suppressed by contracting their tensors into a neighbor, without
increasing any remaining bond dimension.

Put
\begin{equation}\label{eq:alltemp-constant}
 a_*=\frac{\sinh^2(2j_0)}
 {16\Delta^2\exp\{4(2\Delta-1)j_1+8H\}},
\end{equation}
and choose $0<\epsilon_*\le1/2$ such that
\begin{equation}\label{eq:fixed-accuracy}
 4\epsilon_*\log2+3h_2(\epsilon_*)\le a_*/2.
\end{equation}

\begin{maintheorem}[Optimal tree bond dimension]\label{index:maintheorem-17001}\label{thm:carving}
For every law \eqref{eq:general-ising} satisfying
\eqref{eq:bounded-couplings}, and every $0\le\epsilon\le\epsilon_*$,
\begin{equation}\label{eq:carving-characterization}
 \frac{a_*}{2}\cw(G)
 \le\log B^\mathbb C_\epsilon(\mu)
 \le\log B^\mathbb R_\epsilon(\mu)
 \le\log B^+_\epsilon(\mu)
 \le(\log2)\cw(G).
\end{equation}
The upper bound represents $\mu$ itself. The constants depend only on
$\Delta,j_0,j_1,H$, and the interactions may have arbitrary signs.
\end{maintheorem}

The lower bound compares the same partition in two different graphs.
In $G$, crossing interactions retain mutual information at their endpoints.
In the representation tree, the cut matrix has rank at most the dimension
of its single hidden bond. Restricting the comparison to the physical
endpoints makes the entropy-continuity loss proportional to the number of
crossing edges. Figure~\ref{fig:carving-geometry} displays this localization.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 spinA/.style={circle,fill=Blue,text=white,inner sep=0pt,minimum size=5.7mm,font=\scriptsize},
 spinB/.style={circle,fill=Ochre,text=white,inner sep=0pt,minimum size=5.7mm,font=\scriptsize},
 joint/.style={circle,fill=Ink,inner sep=1.7pt}]
\node[font=\small\scshape] at (2.55,4.85) {Physical interaction graph $G$};
\node[font=\small\scshape] at (10.1,4.85) {A freely chosen representation tree};
\begin{scope}[shift={(2.55,2.15)}]
 \draw[dashed,Ink!65] (0,0) circle[radius=1.48];
 \foreach \i/\a in {1/90,2/162,3/234,4/306,5/18} {
  \coordinate (a\i) at (\a:1.98);
  \coordinate (b\i) at (\a:.91);
 }
 \draw[Blue,thick] (a1)--(a2)--(a3)--(a4)--(a5)--cycle;
 \draw[Ochre,thick] (b1)--(b3)--(b5)--(b2)--(b4)--cycle;
 \foreach \i in {1,...,5} {\draw[Teal,line width=1.7pt] (a\i)--(b\i);}
 \foreach \i in {1,...,5} {
  \node[spinA] at (a\i) {\i};
  \pgfmathtruncatemacro{\j}{\i+5}
  \node[spinB] at (b\i) {\j};
 }
 \node[font=\scriptsize,fill=white,inner sep=1pt] at (1.65,1.3) {$\partial_G A$};
\end{scope}
\node[align=center,font=\small] at (2.55,-.95)
 {$U_A=\{1,\ldots,5\}$, $U_B=\{6,\ldots,10\}$\\$m=5$, $r=10$};
\draw[dashed,Ink!65] (10.1,-.25)--(10.1,4.25);
\coordinate (l) at (9.1,2.2);\coordinate (r) at (11.1,2.2);
\coordinate (lu) at (8.35,3.5);\coordinate (ld) at (8.35,1.05);
\coordinate (ll) at (7.85,.4);
\coordinate (ru) at (11.85,3.5);\coordinate (rd) at (11.85,1.05);
\coordinate (rr) at (12.35,.4);
\foreach \name/\xx/\yy in {aone/7.6/4.1,atwo/7.6/3.0,athree/7.5/1.95,afour/7.1/.75,afive/7.1/-.05,
 bone/12.6/4.1,btwo/12.6/3.0,bthree/12.7/1.95,bfour/13.1/.75,bfive/13.1/-.05} {
 \coordinate (\name) at (\xx,\yy);
}
\draw[Blue,thick] (l)--(lu)--(aone) (lu)--(atwo)
 (l)--(ld)--(athree) (ld)--(ll)--(afour) (ll)--(afive);
\draw[Ochre,thick] (r)--(ru)--(bone) (ru)--(btwo)
 (r)--(rd)--(bthree) (rd)--(rr)--(bfour) (rr)--(bfive);
\draw[Teal,line width=2pt] (l)--node[above=4pt,fill=white,inner sep=2pt] {$z\in[D]$}(r);
\foreach \v in {l,r,lu,ld,ll,ru,rd,rr}{\node[joint] at (\v) {};}
\foreach \v/\i in {aone/1,atwo/2,athree/3,afour/4,afive/5}{\node[spinA] at (\v) {\i};}
\foreach \v/\i in {bone/6,btwo/7, bthree/8,bfour/9,bfive/10}{\node[spinB] at (\v) {\i};}
\node[align=center,font=\small] at (10.1,-.95)
 {$\nu(x_A,x_B)=\sum_{z=1}^D L_z(x_A)R_z(x_B)$\\$\operatorname{rank}\nu_{A,B}\le D$};
\draw[Ink!20] (.2,-1.6)--(13.45,-1.6);
\node[align=center,font=\small] at (6.8,-2.08)
 {$\displaystyle a_*m\ \le\ I_\mu(X_{U_A};X_{U_B})
 \ \le\ \log D+2r\epsilon\log2+3h_2(\epsilon).$};
\end{tikzpicture}
\caption{One partition, two geometries. The five highlighted spokes in the
Petersen graph join the physical endpoint sets $U_A$ and $U_B$. Deleting the
highlighted edge of the representation tree gives the same observed partition.
The Gibbs kernels inside either side preserve the endpoint mutual information.
The tree cut bounds ordinary matrix rank even when $L_z,R_z$ have signs or
complex entries. At total-variation error $\epsilon$, entropy continuity is
applied to the $r$ endpoints. Since $r\le2m$ for every physical cut, a fixed
accuracy preserves a positive information cost per crossing edge.}
\label{fig:carving-geometry}\label{fig:network-cut}
\end{figure}

\FloatBarrier

\section{Boundary information and the tree theorem}\label{sec:tree-proof}
For $V=A\sqcup B$, let
\[
 U_A=\{i\in A:\exists j\in B,\ ij\in E\},\qquad
 U_B=\{j\in B:\exists i\in A,\ ij\in E\}.
\]
Write $m=|E(A,B)|$ and $r=|U_A|+|U_B|\le\min(d,2m)$.

\begin{lemma}[Information at a physical cut]\label{index:lemma-17001}\label{lem:boundary-information}
Under \eqref{eq:bounded-couplings},
\begin{equation}\label{eq:boundary-information}
 I_\mu(X_A;X_B)=I_\mu(X_{U_A};X_{U_B})\ge a_*m.
\end{equation}
\end{lemma}
\begin{proof}
Put $A_0=A\setminus U_A$ and $B_0=B\setminus U_B$. Since every crossing
interaction joins $U_A$ to $U_B$, the Gibbs factors give
\begin{equation}\label{eq:boundary-kernels}
 \mu(a_0,u,b_0,v)=\mu(a_0\mid u)\mu(b_0\mid v)\mu(u,v).
\end{equation}
After division by $\mu_A(a_0,u)\mu_B(b_0,v)$, the two conditional kernels
cancel. Integrating the logarithm proves the equality in
\eqref{eq:boundary-information}~\cite{WVHC}. Thus the spins away from the crossing
endpoints can be removed before comparing approximation errors.

Choose an induced matching among the crossing edges greedily. A selected
edge has at most $2\Delta$ vertices in the union of its endpoints' closed
neighborhoods, and at most $2\Delta^2$ crossing edges touch this union.
Removing those candidates at each step gives $s\ge m/(2\Delta^2)$ selected
edges. The matching is induced in the whole graph $G$.
Let $A_1,B_1$ be its endpoints and set $A'=A\setminus A_1$,
$B'=B\setminus B_1$. Conditional on $X_{A'},X_{B'}$, the law on
$A_1\cup B_1$ factors over the selected pairs.
For any bipartite random vector the chain rule gives
\begin{align*}
 I(A',A_1;B',B_1)
 ={}&I(A';B')+I(A_1;B'\mid A')\\
 &+I(A';B_1\mid B')+I(A_1;B_1\mid A',B'),
\end{align*}
where each set denotes its spin vector. Hence the conditional
sum of pair mutual informations is a lower bound for $I(X_A;X_B)$.

Each selected pair has conditional density
$p(x,y)=Z_p^{-1}e^{Jxy+ux+vy}$, where
$|u|,|v|\le H+(\Delta-1)j_1$. Its $2\times2$ determinant satisfies
\[
 |\det p|=\frac{2|\sinh(2J)|}{Z_p^2},\qquad
 Z_p\le4e^{(2\Delta-1)j_1+2H}.
\]
For a binary pair, the four entries of $p-p_X\otimes p_Y$ are
$\det p,-\det p,-\det p,\det p$. Pinsker's inequality therefore gives
\[
 I_p(X;Y)\ge2\TV(p,p_X\otimes p_Y)^2
 =8|\det p|^2
 \ge\frac{\sinh^2(2j_0)}
 {8e^{4(2\Delta-1)j_1+8H}}.
\]
Sum over the matching and use its size bound.
\end{proof}

\begin{lemma}[Information and ordinary matrix rank]\label{index:lemma-17002}\label{lem:rank-information}
For any joint probability matrix $P$, with marginal vectors $p,q$,
\begin{equation}\label{eq:rank-information}
 I(P)\le\log\operatorname{rank}P.
\end{equation}
\end{lemma}
\begin{proof}
Delete zero marginal rows and columns and put
$C_{xy}=P_{xy}/\sqrt{p_xq_y}$. Cauchy--Schwarz under $P$ gives
\[
 |u^TCv|=
 \left|\mathbb E_P\frac{u_X}{\sqrt{p_X}}\frac{v_Y}{\sqrt{q_Y}}\right|
 \le\|u\|_2\|v\|_2,
\]
so every singular value of $C$ is at most one. Jensen's inequality yields
\[
 I(P)\le\log\sum_{x,y}\frac{P_{xy}^2}{p_xq_y}
 =\log\|C\|_F^2\le\log\operatorname{rank}C
 =\log\operatorname{rank}P.
\]
\end{proof}

\begin{lemma}[Continuity across a cut]\label{index:lemma-17003}\label{lem:mi-continuity}
If two laws $\rho,\nu$ on $r$ binary coordinates have total variation at
most $\epsilon\le1/2$, then every partition of those coordinates satisfies
\[
 |I_\rho(X_A;X_B)-I_\nu(X_A;X_B)|
 \le2r\epsilon\log2+3h_2(\epsilon).
\]
\end{lemma}
\begin{proof}
A one-atom marginal has entropy zero. For laws on $M\ge2$ atoms take a maximal coupling with mismatch probability
$\eta$. If $E$ indicates mismatch, then
$H(X\mid Y),H(Y\mid X)\le h_2(\eta)+\eta\log(M-1)$.
Thus $|H(X)-H(Y)|$ has the same upper bound. Apply this to both marginals
and the joint law, using $\eta\le\epsilon$ and monotonicity on $[0,1/2]$.
\end{proof}

\begin{proposition}[Localized rank lower bound]\label{index:proposition-17001}\label{prop:localized-cut}
For any probability law $\nu$ with $\TV(\mu,\nu)\le\epsilon\le1/2$, let
$R_{A,B}$ be the matrix rank of its $A|B$ flattening. Then
\begin{equation}\label{eq:tv-rank}
 \log R_{A,B}\ge a_*m-2r\epsilon\log2-3h_2(\epsilon).
\end{equation}
\end{proposition}
\begin{proof}
Marginalization to $U_A,U_B$ contracts total variation and cannot increase
matrix rank. Apply the preceding three lemmas to that marginal. The passage from the full cut to its endpoint matrix is the localization displayed in Figure~\ref{fig:carving-geometry}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:carving}: lower bound]
At a tree edge $e$ the probability matrix has rank at most $D_e$, since
contracting the two components writes it as a sum of $D_e$ outer products.
The factorization is valid for real and complex tensor entries. Choose an
edge with $m=w_G(T)$. If $m=0$ the result is immediate. Otherwise
$r\le2m$, and \eqref{eq:fixed-accuracy} gives
\[
 \log D_e\ge a_*m-4m\epsilon\log2-3h_2(\epsilon)
 \ge\frac{a_*}{2}m\ge\frac{a_*}{2}\cw(G).
\]
The estimate applies to every allowed representation tree.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:carving}: upper bound]
Choose a carving tree attaining $\cw(G)$ and root it by subdividing one
edge. Every nonleaf node has two children. For a node $v$, let $S_v$ be
its descendant leaves and let
\[
 B_v=\{i\in S_v:\exists j\notin S_v,\ ij\in E\}.
\]
The parent bond carries an assignment $z_v\in\{-1,1\}^{B_v}$, so its
dimension is $2^{|B_v|}\le2^{|E(S_v,V\setminus S_v)|}$.
At leaf $i$, multiply $e^{h_ix_i}$ by the indicator $z_i(i)=x_i$;
an isolated vertex has a singleton bond and only the field factor.
If $v$ has children $v_1,v_2$, use the tensor
\begin{equation}\label{eq:boundary-tensor}
 T_v(z_v,z_1,z_2)=C_v(z_v,z_1,z_2)
 \exp\!\sum_{\substack{i\in S_{v_1},\,j\in S_{v_2}\\ij\in E}}
          J_{ij}z_1(i)z_2(j),
\end{equation}
where $C_v$ enforces agreement between $z_v$ and the corresponding input
coordinates. The relations
$B_v\cap S_{v_j}\subseteq B_{v_j}$ and
$ij\in E(S_{v_1},S_{v_2})\Rightarrow i\in B_{v_1},j\in B_{v_2}$
make this formula well defined. At the root there is no output bond;
multiply its tensor by $Z^{-1}$.

For each observed spin configuration, the consistency constraints force
$z_v=x|_{B_v}$ at every node. A physical interaction $ij$ enters
\eqref{eq:boundary-tensor} at the unique lowest common ancestor of its
leaves, while each field enters at its own leaf. The contraction is
therefore \eqref{eq:general-ising}. Every tensor is nonnegative and every
bond is at most $2^{\cw(G)}$. Figure~\ref{fig:boundary-merge} shows the
single-node factor allocation used by this construction.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 vertex/.style={circle,draw=Ink,fill=white,minimum size=6mm,inner sep=1pt}]
\fill[PaleBlue] (-.45,-.45) rectangle (2.45,.55);
\fill[PaleOchre] (3.45,-.45) rectangle (6.45,.55);
\node[vertex] (one) at (0,0) {$1$};
\node[vertex] (two) at (2,0) {$2$};
\node[vertex] (three) at (4,0) {$3$};
\node[vertex] (four) at (6,0) {$4$};
\node[vertex] (five) at (2,1.65) {$5$};
\draw[Blue,thick] (one)--(two);
\draw[Ochre,thick] (three)--(four);
\draw[Teal,very thick] (two)--node[above] {$J_{23}$}(three);
\draw[dashed,Ink,thick] (two)--(five);
\node[font=\small] at (1,-.85) {$S_1=\{1,2\}$, $B_1=\{2\}$};
\node[font=\small] at (5,-.85) {$S_2=\{3,4\}$, $B_2=\{3\}$};
\node[font=\small] at (3,2.25) {$S_v=\{1,2,3,4\}$, $B_v=\{2\}$};
\node[circle,fill=Ink,inner sep=2.5pt] (v) at (10,0) {};
\draw[Blue,thick] (8.45,-1.15)--node[left] {$z_1(2)$}(v);
\draw[Ochre,thick] (11.55,-1.15)--node[right] {$z_2(3)$}(v);
\draw[Teal,thick] (v)--node[right] {$z_v(2)$}(10,1.6);
\node[align=center,font=\small] at (10,2.25) {One merge tensor};
\node[align=center,font=\small] at (6.7,-2.05)
 {$\displaystyle T_v(z_v,z_1,z_2)
 =\mathbf1_{\{z_v(2)=z_1(2)\}}
   e^{J_{23}z_1(2)z_2(3)}.$};
\end{tikzpicture}
\caption{Boundary-spin construction at a single merge. The parent retains
only spin $2$, which still meets the exterior vertex $5$. The interaction
$23$ is inserted where its two leaves first share an ancestor. Internal
interactions $12$ and $34$ have already entered their child tensors. Summing
over the two child boundary assignments therefore counts each physical
interaction once and retains the parent boundary assignment.}
\label{fig:boundary-merge}
\end{figure}

\begin{corollary}[Complex amplitude trees]\label{index:corollary-17001}\label{cor:born-trees}
Suppose a complex tree represents an amplitude $\psi$ and its probability
output is $|\psi(x)|^2/\sum_y|\psi(y)|^2$. Let $B^{\rm Born}_\epsilon(\mu)$
be the smallest maximum bond dimension at total variation error
$\epsilon\le\epsilon_*$. Then
\[
 \frac{a_*}{4}\cw(G)\le\log B^{\rm Born}_\epsilon(\mu)
 \le(\log2)\cw(G).
\]
\end{corollary}
\begin{proof}
An amplitude of cut rank at most $D_e$ gives a probability matrix of rank
at most $D_e^2$, by expanding its modulus squared. The lower-bound proof
therefore applies with $2\log D_e$. For the upper bound, the preceding
construction with half the couplings and fields and root factor
$Z^{-1/2}$ represents $\sqrt\mu$.
\end{proof}

\begin{corollary}[Bounded, polynomial and subexponential tree bonds]\label{index:corollary-17002}
\label{cor:tree-growth-classes}
Consider any graph family with uniform bounds
$\Delta,j_0,j_1,H$, and fix $0\le\epsilon\le\epsilon_*$. In each of the
nonnegative, real, complex and Born-amplitude models:
\begin{enumerate}[label=(\roman*)]
\item the optimal tree bond dimensions are uniformly bounded if and only if
$\cw(G)=O(1)$;
\item they are bounded by a polynomial in $d$ if and only if
$\cw(G)=O(\log d)$;
\item they are $\exp(o(d))$ if and only if $\cw(G)=o(d)$.
\end{enumerate}
\end{corollary}
\begin{proof}
Take logarithms in Theorem~\ref{thm:carving} and
Corollary~\ref{cor:born-trees}; their constants are uniform along the family.
\end{proof}

Carving width also controls contraction trees of a specified tensor network
\cite{JAW2019}; treewidth controls contraction algorithms
\cite{MS2008}. Theorem~\ref{thm:carving} minimizes over all probability
representations of the Ising law, including their topology. Its proof
retains the spatial Markov factorization \eqref{eq:boundary-kernels}, so
the dimension in the entropy-continuity estimate is the physical cut
boundary rather than the ambient graph.

\section{Sharper entropy bounds in the Dobrushin region}\label{sec:dobrushin}
We now specialize the interactions to $J_{ij}=\beta>0$ and the fields to zero. Write
\[
 \mu_G(x)=Z_G^{-1}\exp\!\left(\beta\sum_{ij\in E}x_ix_j\right),
 \qquad x\in\{-1,1\}^V.
\]
Put $t=\tanh\beta$, $c=\Delta t$ and $k=(1-c)^2$. The forward-entropy and total-variation estimates require only
\begin{equation}\label{eq:regime}
 \beta>0,\qquad c<1.
\end{equation}
The reverse-entropy optimum below additionally assumes $\beta\Delta\le k$;
Theorem~\ref{thm:block-variational} replaces this scalar condition by a block
spectral condition.
For a cut $V=A\sqcup B$, let $m=|E(A,B)|$. Write $\mu_A^0,\mu_B^0$ for the zero-field Gibbs laws on the induced subgraphs, with partition functions $Z_A,Z_B$.

The mutual-information coefficient in this section is sharper than the uniform coefficient $a_*$ when the interactions are weak.

\begin{samepage}
\begin{theorem}\label{index:theorem-17001}\label{thm:cut}
Under \eqref{eq:regime}, every mixture
\[
 \nu=\sum_{r=1}^R\alpha_r\nu_{A,r}\otimes\nu_{B,r},
 \qquad \alpha_r\ge0,\quad\sum_r\alpha_r=1,
\]
satisfies
\begin{equation}\label{eq:forward}
 D(\mu_G\Vert\nu)\ge\frac{mk\tanh^2\beta}{4\Delta}-\log R.
\end{equation}
If $\beta\Delta\le k$ also holds, then
\begin{equation}\label{eq:exact-optimum}
 \inf_{\rho_A,\rho_B}D(\rho_A\otimes\rho_B\Vert\mu_G)
 =\log\frac{Z_G}{Z_AZ_B},
\end{equation}
and the product $\mu_A^0\otimes\mu_B^0$ attains the infimum. Every such mixture then also satisfies
\begin{equation}\label{eq:reverse}
 D(\nu\Vert\mu_G)\ge m\log\cosh\beta-\log R.
\end{equation}
The component laws may have arbitrary dependence within either side of the cut.
\end{theorem}
\end{samepage}

The forward bound uses the marginal mutual information. The reverse bound identifies the full variational optimum over both block laws under its additional assumption. Their common $\log R$ term is the amount of information that a latent component index can carry.

\begin{corollary}[Every fixed variable order]\label{index:corollary-17003}\label{cor:width}
Fix $\Delta$ and take
\[
 t=\frac1{8\Delta},\qquad
 a=e^{2\beta}=\frac{8\Delta+1}{8\Delta-1},\qquad
 W_G(x)=a^{|\{ij\in E:x_i=x_j\}|}.
\]
These positive rational log-supermodular weights have $O(d)$-bit values and produce $\mu_G$. Suppose every balanced cut has at least $hd$ crossing edges, for fixed $h>0$. Every fixed-order stochastic branching representation or nonnegative tensor-train representation whose output has either direction of relative entropy at most $C\log d$ from $\mu_G$ has width $\exp(\Omega(d))$ at its middle cut. The constants depend only on $\Delta,h,C$.
\end{corollary}

The concentration argument is a finite Dobrushin specialization of the coupling method of Chazottes, Collet, K\"ulske and Redig \cite{CCKR}; we give the constants and proof below. The entropy comparison uses functional domination as in \cite{SV}. The perturbation and causal variational contexts are developed in \cite{HJ,LY}. All statements used here are proved locally.

\begin{research}\label{index:research-17001}
Is the logarithmic bond-dimension law stable under taking a marginal on an arbitrary positive-density set of vertices, and what graph parameter controls the answer?
\end{research}

\section{Concentration with arbitrary fields and pinning}\label{sec:concentration}
For a real function $F$ on spin configurations, let $L_i$ be the maximum change under a flip at $i$.

\begin{lemma}\label{index:lemma-17004}\label{lem:concentration}
For the interactions above, arbitrary external fields and any pinning,
\begin{equation}\label{eq:concentration}
 \log\E e^{s(F-\E F)}
 \le\frac{s^2}{8(1-c)^2}\sum_iL_i^2.
\end{equation}
The same bound holds for a product of two such laws, using the oscillations on the two copies.
\end{lemma}
\begin{proof}
Changing one neighbouring spin changes a heat-bath conditional Bernoulli law in total variation by at most $t$. Let $C=t\operatorname{Adj}(G)$; its row and column sums are at most $c$. Reveal spins in any order. After the two possible values of the currently revealed spin $j$, couple the remaining heat-bath chains on $U$ with the same updated site and uniform random variable. A stationary coupling exists on the finite pair space and has the desired Gibbs marginals. Its mismatch probabilities satisfy
\[
 p_i\le C_{ij}+\sum_{\ell\in U}C_{i\ell}p_\ell,
 \qquad p\le(I-C_U)^{-1}C_{Uj}.
\]
The first inequality follows from stationarity at an update of $i$ and successive changes of disagreeing neighbours. The inverse exists by $c<1$.

The range length of the conditional expectation of $F$ at the reveal of $j$ is at most
\[
 L_j+\sum_{i\in U}L_ip_i\le[(I-C)^{-1}L]_j=:b_j.
\]
Expanding the inverse in nonnegative powers proves the final comparison, since paths confined to $U$ are among all graph paths. The conditional Hoeffding lemma applied to each Doob martingale difference gives log moment generating function at most $s^2\sum_jb_j^2/8$. Symmetry and the row bound imply $\|C\|_{2\to2}\le c$, so $\sum_jb_j^2\le(1-c)^{-2}\sum_iL_i^2$. Pinning changes fields and deletes vertices, preserving the bound. Two copies use a block diagonal influence matrix.
\end{proof}

For a zero-field internal law, spin-flip symmetry gives mean zero. Apply \eqref{eq:concentration} to $F=a\cdot X$ to obtain
\begin{equation}\label{eq:linear-mgf}
 \log\E_{\mu_A^0}e^{a\cdot X}\le\frac{\|a\|_2^2}{2k}.
\end{equation}
The entropy inequality
\[
 D(\rho\Vert\sigma)\ge\E_\rho F-\log\E_\sigma e^F
\]
follows by comparing $\rho$ with the exponential tilt of $\sigma$. Choosing $a=ku$, where $u_i=\E_\rho X_i$, gives
\begin{equation}\label{eq:mean-entropy}
 D(\rho_A\Vert\mu_A^0)\ge\frac{k}{2}\|u\|_2^2.
\end{equation}

\section{The block variational optimum and its stability}

The scalar degree condition controls a quadratic form in the block mean vectors.
Keeping that form gives a theorem for different couplings and arbitrary block
laws. It also identifies how close a nearly optimal product must be to the
optimizer.

\begin{theorem}\label{index:theorem-17002}\label{thm:block-variational}
Partition a finite spin set into blocks $V_1,\ldots,V_s$. Let $\sigma_a$ be a
strictly positive, mean-zero law on $\{-1,1\}^{V_a}$. Let $K_a$ be a real
symmetric positive-definite matrix such that
\begin{equation}\label{eq:block-subgaussian}
 \log\mathbb E_{\sigma_a}e^{u\cdot X}
 \le\frac12u^TK_a^{-1}u
 \quad(u\in\mathbb R^{V_a}).
\end{equation}
Let $J$ be a real symmetric matrix whose diagonal blocks vanish, put
$K=\operatorname{diag}(K_1,\ldots,K_s)$, and define
\[
 \theta=\lambda_{\max}(K^{-1/2}JK^{-1/2}),\qquad
 d\mu=\mathcal Z^{-1}e^{X^TJX/2}\,d(\sigma_1\otimes\cdots\otimes\sigma_s).
\]
If $\theta\le1$, then
\begin{equation}\label{eq:block-optimum}
 \inf_{\rho_1,\ldots,\rho_s}
 D(\rho_1\otimes\cdots\otimes\rho_s\Vert\mu)=\log\mathcal Z,
\end{equation}
attained by $\sigma_1\otimes\cdots\otimes\sigma_s$. More precisely,
\begin{equation}\label{eq:block-stability}
 D(\otimes_a\rho_a\Vert\mu)-\log\mathcal Z
 \ge(1-\theta)\sum_aD(\rho_a\Vert\sigma_a).
\end{equation}
When $\theta<1$, this product is the unique optimizer. An $R$-component
mixture of arbitrary products across these blocks satisfies
\[
 D(\nu\Vert\mu)\ge\log\mathcal Z-\log R.
\]
\end{theorem}
\begin{proof}
The matrix $K^{-1/2}JK^{-1/2}$ has zero diagonal blocks and hence trace
zero, so $\theta\ge0$. Its largest eigenvalue gives
$m^TJm\le\theta m^TKm$ for every real vector $m$.
Let $m_a=\mathbb E_{\rho_a}X$. The entropy inequality applied to
\eqref{eq:block-subgaussian} at $u=K_a m_a$ gives
\[
 D(\rho_a\Vert\sigma_a)\ge\frac12m_a^TK_am_a.
\]
Since the diagonal blocks of $J$ vanish, a product law has cross energy
$m^TJm/2$. Therefore
\begin{align*}
 D(\otimes_a\rho_a\Vert\mu)-\log\mathcal Z
 &=\sum_aD(\rho_a\Vert\sigma_a)-\tfrac12m^TJm\\
 &\ge\sum_aD(\rho_a\Vert\sigma_a)-\tfrac\theta2m^TKm\\
 &\ge(1-\theta)\sum_aD(\rho_a\Vert\sigma_a).
\end{align*}
The base product has zero mean in every block and attains equality in
\eqref{eq:block-optimum}. If $\theta<1$, equality forces every divergence
in the last expression to vanish. For a mixture, entropy increases by at
most the entropy of its component index, while the energy is affine.
Applying the product bound componentwise gives the last assertion.
\end{proof}

For a zero-field Ising law in block $V_a$ with possibly unequal couplings,
let $c_a<1$ bound the row sums of its internal influence matrix
$(\tanh|J_{ij}|)_{i,j\in V_a}$. The proof of
Lemma~\ref{lem:concentration} gives
\eqref{eq:block-subgaussian} with $K_a=(1-c_a)^2I$.
Thus the block theorem tests the cross-interaction matrix, while
each block retains its full internal Gibbs law. It requires no separate
Dobrushin assumption on the complete graph. If all Ising interactions
are nonnegative, the high-temperature expansion used below gives
\[
 \log\mathcal Z\ge\sum_{ij\text{ crossing blocks}}\log\cosh J_{ij}.
\]
The scalar cut theorem follows by taking two blocks and bounding
$\|J\|_{2\to2}$ by $\beta\Delta$.

The upper spectral condition also allows large negative eigenvalues.
For example, take $s\ge2$ singleton blocks with symmetric Bernoulli base laws
and set $J_{ij}=-c$ for $i\ne j$, where $0<c<1$.
Here $K=I$, the largest eigenvalue is $c$, and the remaining eigenvalue
is $-c(s-1)$. The uniform product is therefore the unique variational
optimizer for every $s$, with stability constant $1-c$.

\section{The optimum and the two entropy directions}
\begin{proof}[Proof of \eqref{eq:exact-optimum} and \eqref{eq:reverse}]
Let $u_i=\E_{\rho_A}X_i$ and $v_j=\E_{\rho_B}X_j$. Expanding the logarithm of the density gives
\begin{align*}
 D(\rho_A\otimes\rho_B\Vert\mu_G)
 ={}&D(\rho_A\Vert\mu_A^0)+D(\rho_B\Vert\mu_B^0)
 +\log\frac{Z_G}{Z_AZ_B}
 -\beta\sum_{ij\in E(A,B)}u_iv_j.
\end{align*}
By $2|u_iv_j|\le u_i^2+v_j^2$, the last sum has absolute value at most $\Delta(\|u\|_2^2+\|v\|_2^2)/2$. Equation \eqref{eq:mean-entropy} and $\beta\Delta\le k$ prove the lower bound. The product of the internal Gibbs laws has zero mean vectors and attains equality.

Zero-field ferromagnetic spin correlations are nonnegative. Indeed, expand each interaction as $\cosh\beta(1+tX_iX_j)$: after spin summation, the correlation numerator is the sum of nonnegative edge weights with the specified odd boundary. Consequently
\begin{equation}\label{eq:cross-z}
 \frac{Z_G}{Z_AZ_B}
 = (\cosh\beta)^m\E_{\mu_A^0\otimes\mu_B^0}
 \prod_{ij\in E(A,B)}(1+tX_iX_j)
 \ge(\cosh\beta)^m.
\end{equation}
Each term factors into two nonnegative internal correlations, and the constant term is one.

For any weight $W=e^\Phi$, write $\cF_\Phi(\rho)=H(\rho)+\E_\rho\Phi$. The Gibbs identity is
\begin{equation}\label{eq:gibbs}
 \log Z-\cF_\Phi(\rho)=D(\rho\Vert\mu).
\end{equation}
The component index in a mixture gives
\[
 H(\nu)\le H(\alpha)+\sum_r\alpha_rH(\nu_r),\qquad
 \cF_\Phi(\nu)\le\log R+\log Z_A+\log Z_B.
\]
Subtracting from $\log Z_G$ and using \eqref{eq:cross-z} proves \eqref{eq:reverse}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:forward}]
Restoring one deleted edge changes its correlation from $r\ge0$ to $(r+t)/(1+rt)\ge t$. Thus for
$S=\sum_{ij\in E(A,B)}X_iX_j$ we have $\E_{\mu_G}S\ge mt$.
Let $\mu_A,\mu_B$ be the marginals of the full model. Under $\mu_A\otimes\mu_B$, spin-flip symmetry gives $\E S=0$. Realize this product using the $A$ coordinates of one full Gibbs sample and the $B$ coordinates of an independent sample. Its oscillations satisfy
\[
 \sum_iL_i^2=4\sum_{v\in V}\deg_{A,B}(v)^2\le8\Delta m.
\]
Lemma~\ref{lem:concentration} yields
$\log\E_{\mu_A\otimes\mu_B}e^{sS}\le s^2\Delta m/k$.
The entropy inequality at $s=kt/(2\Delta)$ gives
\begin{equation}\label{eq:mutual}
 I_{\mu_G}(X_A;X_B)
 \ge\frac{mkt^2}{4\Delta}.
\end{equation}

For any law $\rho$ and an $R$-component cut-product mixture $\nu$, we claim
\begin{equation}\label{eq:mi-mixture}
 D(\rho\Vert\nu)\ge I_\rho(X_A;X_B)-\log R.
\end{equation}
If the divergence is finite, extend $\rho$ by the posterior component law of $\nu$, setting $\gamma(a,b,r)=\rho(a,b)\nu(r\mid a,b)$. Its divergence from the joint mixture law equals $D(\rho\Vert\nu)$. Conditional divergence decomposition bounds this below by $I_\gamma(X_A;X_B\mid r)$, while the chain rule gives
\[
 I_\rho(X_A;X_B)
 \le I_\gamma(X_A;X_B\mid r)+H_\gamma(r)
 \le I_\gamma(X_A;X_B\mid r)+\log R.
\]
The infinite-divergence case is immediate. Equations \eqref{eq:mutual} and \eqref{eq:mi-mixture} prove the result.
\end{proof}

\section{Positive width and efficient sampling}
\begin{proof}[Proof of Corollary~\ref{cor:width}]
Here $c=1/8$, $k=49/64$, and
\[
 \beta\Delta=\Delta\operatorname{arctanh}(1/(8\Delta))
 \le8/63<49/64.
\]
Thus \eqref{eq:regime} holds. An equality-reward edge factor has diagonal product $a^2\ge1$, proving log-supermodularity. Its product has rational numerator and denominator of $O(|E|)=O(d)$ bits. Since
$a^{\mathbf1_{x_i=x_j}}=e^{\beta}e^{\beta x_ix_j}$, it gives $\mu_G$.

For every variable order, the middle cut is balanced. In a stochastic branching representation the past and future are conditionally independent given the cut state. An $R$-state representation therefore gives an $R$-term cut-product mixture. For a nonnegative tensor train, expand its cut index and normalize each nonzero left and right factor; the same conclusion follows. Since $m\ge hd$, both bounds in Theorem~\ref{thm:cut} imply $\log R\ge c_0d-C\log d$ for a fixed $c_0>0$.
\end{proof}

Bounded-degree expander families with the stated balanced-cut property are classical; the conclusion also applies directly to any graph with that property. The underlying laws have fast ordinary samplers. Couple heat-bath chains using common updates. If their Hamming distance is $h$, after one uniformly chosen site update its expected value is at most $[1-(1-c)/d]h$. Coupling to a stationary chain gives
\[
 \|\mathcal L(X_T)-\mu_G\|_{\rm TV}
 \le d\exp[-(1-c)T/d].
\]
The bound survives pinning. The total-variation lower bounds of Theorem~\ref{thm:carving} also apply to signed and complex tensors. The displayed heat-bath chain samples the same target law in polynomial time.

\section{Arbitrary network topology}\label{sec:networks}
Let a finite graph $\mathcal H$ carry one tensor at each vertex. A hidden
edge $e$ is summed over an index set of size $D_e$; observed binary indices
remain free. The entries may be real or complex, and the final contraction
is assumed to be a normalized probability law $\nu$. For a vertex cut
inducing $V=A\sqcup B$, write
\[
 C_{\mathcal H}(A)=\sum_{e\in\partial_{\mathcal H}A}\log D_e.
\]
The physical graph $G$ and representation graph $\mathcal H$ can differ.

\begin{samepage}
\begin{theorem}[Every network cut]\label{index:theorem-17003}\label{thm:network}
Under \eqref{eq:bounded-couplings}, put $m=|E_G(A,B)|$ and
$r=|U_A|+|U_B|$. Every real or complex probability-output network satisfies
\begin{equation}\label{eq:network-tv}
 C_{\mathcal H}(A)\ge a_*m-2r\epsilon\log2-3h_2(\epsilon),
 \qquad \TV(\mu,\nu)\le\epsilon\le\tfrac12.
\end{equation}
For nonnegative tensors, also
\begin{equation}\label{eq:network-forward}
 C_{\mathcal H}(A)\ge a_*m-D(\mu\Vert\nu).
\end{equation}
In the zero-field ferromagnetic specialization \eqref{eq:regime}, the
coefficient $a_*$ in these two bounds can be replaced by
\[
 a_\beta=\frac{(1-\Delta\tanh\beta)^2\tanh^2\beta}{4\Delta}.
\]
For nonnegative tensors and $\beta\Delta\le(1-\Delta\tanh\beta)^2$,
\begin{equation}\label{eq:network-reverse}
 C_{\mathcal H}(A)\ge m\log\cosh\beta-D(\nu\Vert\mu_G).
\end{equation}
\end{theorem}
\end{samepage}
\begin{proof}
Fixing the crossing indices and contracting each side writes the cut
matrix as a sum of at most $\prod_{e\in\partial_{\mathcal H}A}D_e$
rank-one matrices. Marginalization to $U_A,U_B$ cannot increase rank.
Proposition~\ref{prop:localized-cut} gives \eqref{eq:network-tv}.
For nonnegative tensors each nonzero term can be normalized, giving a
mixture of at most that many product laws. Equation~\eqref{eq:mi-mixture}
and Lemma~\ref{lem:boundary-information} prove
\eqref{eq:network-forward}. Equations~\eqref{eq:mutual} and
\eqref{eq:reverse} give the specialized bounds.
\end{proof}

\begin{corollary}[Every tree topology]\label{index:corollary-17004}\label{cor:alltrees}
Suppose $|E_G(A,B)|\ge hd$ whenever $d/3\le|A|\le2d/3$, with $h>0$.
Under \eqref{eq:bounded-couplings}, every real or complex tree representation
of a probability law within total variation $\epsilon_*$ of $\mu$ has
maximum bond dimension at least $\exp(a_*hd/2)$.
In the zero-field specialization \eqref{eq:regime}, for each fixed
\[
 0<\epsilon_0<\frac{a_\beta h}{2\log2},
\]
the same exponential conclusion holds at accuracy $\epsilon_0$, for all
sufficiently large $d$. For nonnegative tensors it also holds when
$D(\mu_G\Vert\nu)=o(d)$, or, under the additional reverse-entropy condition,
when $D(\nu\Vert\mu_G)=o(d)$.
\end{corollary}
\begin{proof}
A tree with $d$ unit-weight leaves and internal degree three has an edge
separating between $d/3$ and $2d/3$ leaves. Indeed, at a weighted centroid
all incident components have at most $d/2$ leaves, and one has at least
$d/3$. Thus $\operatorname{cw}(G)\ge hd$, and the first assertion follows
from Theorem~\ref{thm:carving}. For the larger specialized accuracy use
$r\le d$ in \eqref{eq:network-tv}; its coefficient of $d$ is then positive.
The two relative-entropy assertions follow from the corresponding network
bounds.
\end{proof}

\begin{samepage}
\begin{theorem}[Treewidth and bond dimension]\label{index:theorem-17004}\label{thm:treewidth}
Assume \eqref{eq:bounded-couplings} and
$\TV(\mu,\nu)\le\epsilon_*$. Let a real or complex probability-output
network $\mathcal H$ have maximum hidden degree $q$, at most $b$ observed
spins at each vertex, treewidth $w$, and maximum bond dimension $D\ge2$.
Then
\begin{equation}\label{eq:treewidth-carving}
 \frac{a_*}{2}\operatorname{cw}(G)
 \le (w+1)(q\log D+b\log2).
\end{equation}
In the expander setting of Corollary~\ref{cor:alltrees}, with fixed $b,q$,
this implies
\begin{equation}\label{eq:treewidth}
 (w+1)\log D\ge c d.
\end{equation}
The latter conclusion also holds under each of the larger specialized
accuracy or relative-entropy regimes in that corollary, with positivity
required for the relative-entropy cases. In particular, polynomial bond
dimension requires $w=\Omega(d/\log d)$.
\end{theorem}
\end{samepage}
\begin{proof}
Take a tree decomposition with bags $S_t\subseteq V(\mathcal H)$ of size
at most $w+1$. Enlarge $S_t$ to a set $Q_t$ of variables: every hidden
index incident to a vertex in $S_t$, and every observed index attached
there. Its assignment space has size at most
\begin{equation}\label{eq:bag-state}
 D^{q(w+1)}2^{b(w+1)}.
\end{equation}
The bags containing any observed variable form a connected subtree.
For a hidden edge its two endpoint subtrees intersect in a bag containing
both endpoints, so its occurrence is connected as well.

Assign every original tensor to one bag containing its vertex, and expose
each observed index once. A bag tensor is the sum over its full $Q_t$
assignments compatible with the incident separator assignments and exposed
observed indices, of the product of the tensors assigned to that bag.
In particular, variables occurring only in this bag are summed once here.
The connected occurrence property makes the contraction equal to the
original network. Resolve a bag with many incident indices into a binary
tree carrying one common $Q_t$ assignment. Equality tensors propagate that
assignment; each assigned factor and each exposed observed index enters
once, and the common assignment is summed once. This produces a tree
with one observed spin at each leaf and bonds bounded by
\eqref{eq:bag-state}. The construction is algebraic over $\mathbb R$ and
$\mathbb C$ and preserves nonnegativity when present. Theorem~\ref{thm:carving}
now gives \eqref{eq:treewidth-carving}.

For the remaining specialized regimes a balanced separator gives the
stronger allowed accuracies directly. Give each observed spin to one bag
containing its vertex. A weighted centroid bag $S$ leaves components
carrying at most $d/2$ observations. If $b(w+1)>d/3$, then
\eqref{eq:treewidth} follows from $D\ge2$. Otherwise the components outside
$S$ have total weight at least $2d/3$. Choose a union with between $d/3$
and $2d/3$ observations, by taking a component of weight at least $d/3$
if present, or adding smaller components until reaching $d/3$.
At most $q(w+1)$ hidden edges cross this cut. Apply
Theorem~\ref{thm:network} with $r\le d$ and the corresponding error bound.
\end{proof}

The rational laws of Corollary~\ref{cor:width} therefore have polynomial-time
heat-bath samplers while requiring exponentially large tree bonds at fixed
accuracy. A network drawn on $G$ itself can retain bounded bond dimension
and large treewidth, consistently with \eqref{eq:treewidth-carving}.

\section{From a proposal to a lower partition certificate}\label{sec:certificates}
Let $\mu$ be a strictly positive law on a finite set and set $L=\log(1/\min_x\mu(x))$.

\begin{lemma}[Entropy-direction conversion]\label{index:lemma-17005}\label{lem:conversion}
For every probability law $\nu$,
\begin{equation}\label{eq:conversion}
 D(\nu\Vert\mu)\le(1+L)D(\mu\Vert\nu).
\end{equation}
\end{lemma}
\begin{proof}
If $\nu$ has a zero, the right side is infinite. Otherwise put $r=\nu(x)/\mu(x)\le e^L$, $f(r)=r\log r-r+1$ and $g(r)=-\log r+r-1$. For $r\le1$, $f''(r)=1/r\le1/r^2=g''(r)$, and their values and first derivatives agree at one, so $f(r)\le g(r)$. For $1<r\le e^L$,
\[
 \frac{f'(r)}{g'(r)}=\frac{r\log r}{r-1}
 =\log r+\frac{\log r}{r-1}\le L+1.
\]
Integrate from one and sum with weights $\mu(x)$; the linear terms cancel.
\end{proof}

Suppose $W:\{0,1\}^d\to\Q_{>0}$ has numerators and denominators of at most $B$ bits. Then $2^{-B}\le W(x)\le2^B$, so for $\mu=W/Z$ one may take
\begin{equation}\label{eq:bit-L}
 L=(d+2B)\log2.
\end{equation}
This remains valid after pinning, with the same upper bound.

\begin{samepage}
\begin{theorem}[Validation from a likelihood]\label{index:theorem-17005}\label{thm:validation}
Let $\nu$ be any normalized probability law on $\{0,1\}^d$ that can be sampled and whose likelihood can be evaluated at sampled points. For $0<\eta<1$, $a>0$ and $0<\delta<1$, put
\[
 T=d\log2+\log(1/\eta),\qquad
 N\ge\frac{(2B\log2+T)^2}{2a^2}\log\frac2\delta.
\]
For independent $X_j\sim\nu$, set
\[
 Y_j=\log W(X_j)+\min\{-\log\nu(X_j),T\},\qquad
 \ell=N^{-1}\sum_jY_j-a.
\]
With probability at least $1-\delta$,
\begin{equation}\label{eq:certificate}
 \ell\le\log Z,\qquad
 \log Z-\ell\le D(\nu\Vert\mu)+\eta+2a.
\end{equation}
In particular, $D(\mu\Vert\nu)\le\tau$ replaces the divergence on the right by $(1+(d+2B)\log2)\tau$.
\end{theorem}
\end{samepage}
\begin{proof}
For a law on $M$ atoms,
\[
 \Pr_\nu\{-\log\nu(X)>\log M+t\}\le e^{-t},
\]
since each contributing atom has mass below $e^{-t}/M$. Integrating above $T=\log M+\log(1/\eta)$ shows that truncation loses at most $\eta$ of entropy. The score $Y$ has range length at most $2B\log2+T$, so Hoeffding's inequality gives $|\overline Y-\E Y|\le a$ with the stated confidence. Equation \eqref{eq:gibbs} now proves \eqref{eq:certificate}. Lemma~\ref{lem:conversion} and \eqref{eq:bit-L} give the last assertion.
\end{proof}

The lower certificate remains sound even if the proposal has poor entropy error, because it uses a valid law and its likelihood. If a proposal construction succeeds in its entropy guarantee with probability at least $2/3$, independent repetition and validation with a divided failure budget permit taking the largest certificate. Polynomially controlled sampling and logarithmic evaluation errors can be absorbed into the score tolerance. The theorem itself assumes neither access to $Z$ nor a sampler for $\mu$.

\section{Computed losses of simpler variational families}\label{sec:pairs}
Let $m\ge2$, $d=2m$, $J=2m\log2$ and $\eta=e^{-J}$. Define
\[
 W_m(x)=\prod_{i=1}^m
 \begin{cases}1,&x_{2i-1}=x_{2i},\\\eta,&x_{2i-1}\ne x_{2i}.\end{cases}
 \qquad Z_m=[2(1+\eta)]^m.
\]
Each factor is positive and log-supermodular, and every weight has $O(m^2)$ bits.

\begin{proposition}\label{index:proposition-17002}\label{prop:pairs}
For $\mu_m=W_m/Z_m$, any mixture $\nu$ of $R$ independent-bit product laws satisfies
\[
 D(\nu\Vert\mu_m)\ge m\log2-\log R-2m\,2^{-m}.
\]
If independent standard logistic fields $A_i$ are revealed before maximization and
\[
 U(\Phi)=\E\max_x[\Phi(x)+\textstyle\sum_iA_ix_i],
\]
then
\[
 U(\log W_m)-\log Z_m\ge m\{1-\log[2(1+e^{-J})]\}.
\]
Finally, for the Lov\'asz extension $\Phi^{\rm L}$ of $\Phi=\log W_m$,
\[
 \frac{Z_m}{\int_{[0,1]^{2m}}e^{\Phi^{\rm L}(z)}\,dz}
 =\left[\frac{J^2(1+e^{-J})}{J-1+e^{-J}}\right]^m.
\]
\end{proposition}
\begin{proof}
For one independent pair with success probabilities $p,q$, the free energy is
$F_J(p,q)=h(p)+h(q)-J(p+q-2pq)$, where $h$ is binary entropy. Its maximum is interior, since entropy has infinite inward derivative at the endpoints. The stationary equations are
\[
 \log\frac p{1-p}=J(2q-1),\qquad
 \log\frac q{1-q}=J(2p-1).
\]
Subtracting forces $p=q$ by strict monotonicity of the logit. Complement symmetry gives $p\le1/2$, and
\[
 F_J(p,p)\le2[h(p)-(J/2)p]
 \le2\log(1+e^{-J/2}).
\]
Sum over pairs and use the mixture entropy bound from the proof of Theorem~\ref{thm:cut}. Since $\log Z_m\ge m\log2$ and $\log(1+x)\le x$, the first assertion follows.

Restrict the logistic maximization on each pair to $00,11$. For independent standard logistic $A,B$,
\[
 \E_B(A+B)_+=\log(1+e^A),\qquad
 \E_A\log(1+e^A)=\int_0^1-\log(1-u)\,du=1.
\]
The first identity follows by integrating the logistic tail. Thus $U(\log W_m)\ge m$, proving the second assertion.

On one pair the Lov\'asz extension is $-J|s-t|$, and direct integration gives
\[
 \int_0^1\!\int_0^1e^{-J|s-t|}\,ds\,dt
 =\frac{2(J-1+e^{-J})}{J^2}.
\]
Both the integral and partition function factor over pairs, proving the ratio.
\end{proof}

The first family is easy to sample and count by its pair decomposition. It quantifies the information lost when the chosen representation suppresses those dependencies. The integration ratio also depends on $J$, so a normalization depending only on dimension cannot uniformly convert the displayed continuous integral into the discrete partition sum.

\section{Adaptive threshold smoothing}\label{sec:smoothing}
Let $W$ be any positive log-supermodular weight, $\mu=W/Z$ and $\Phi=\log W$. Its Lov\'asz extension $\Phi^{\rm L}$ is concave. Write the sequential sampler as
\[
 X_i=\mathbf1\{U_i\ge c_i(X_{<i})\},\qquad
 c_i(z)=1-\mu(X_i=1\mid X_{<i}=z),
\]
where the $U_i$ are independent uniform variables. Choose
$0\le a_i(z)\le\min\{c_i(z),1-c_i(z)\}$ and replace each threshold by $c_i(z)+\zeta_i a_i(z)$, with fresh fair signs $\zeta_i$. Let $X^\zeta(U)$ be the resulting causal output and $g(U)=\E_\zeta X^\zeta(U)$.

\begin{proposition}\label{index:proposition-17003}\label{prop:smoothing}
The law averaged over $U,\zeta$ is $\mu$. Define
\[
 \mathcal P(g)=\sum_i\E\left[\log\frac{U_i}{1-U_i}\,g_i(U)\right]
 +\E\Phi^{\rm L}(g(U)).
\]
Then
\[
 0\le\log Z-\mathcal P(g)
 \le\sum_{i,z}\mu(X_{<i}=z)
 \frac{a_i(z)^2}{c_i(z)(1-c_i(z))}.
\]
\end{proposition}
\begin{proof}
Averaging the new sign at a reached prefix gives success probability
$\tfrac12(1-c_i-a_i)+\tfrac12(1-c_i+a_i)=1-c_i$.
Induction preserves the full prefix law. The logistic score of a threshold $c$ is
\[
 \int_c^1\log\frac u{1-u}\,du=h(c).
\]
Its average loss after perturbation is
\[
 h(c)-\tfrac12h(c-a)-\tfrac12h(c+a)
 =\tfrac12D(\Ber(c-a)\Vert\Ber(c))
 +\tfrac12D(\Ber(c+a)\Vert\Ber(c))
 \le\frac{a^2}{c(1-c)},
\]
using $D(P\Vert Q)\le\chi^2(P,Q)$. Concavity gives
$\E\Phi^{\rm L}(g(U))\ge\E\Phi(X^\zeta(U))=\E_\mu\Phi$.
The entropy chain rule and \eqref{eq:gibbs} prove the upper bound.

To prove $\mathcal P(g)\le\log Z$, first take any Boolean causal map $F_i(U_{\le i})$. For each earlier uniform-input history, a set of next-input measure $p$ has logistic integral at most $h(p)$, attained by an upper interval. Conditional Jensen then bounds the summed scores by $H(F(U))$. Adding the energy and using \eqref{eq:gibbs} gives the result for $F$. For fractional causal $g$, integrate the Boolean layers $\mathbf1\{g>s\}$ over $s\in[0,1]$. Their scores average linearly and their energies average to $\Phi^{\rm L}(g)$ by the layer formula for the Lov\'asz extension.
\end{proof}

Choosing $a_i(z)=w_i(z)c_i(z)(1-c_i(z))$ gives loss at most
$\sum_{i,z}\mu(z)w_i(z)^2c_i(z)(1-c_i(z))$. The construction is an existence statement in terms of the model conditionals. A counting algorithm based only on weight evaluation must construct and validate its own proposal; Theorem~\ref{thm:validation} specifies one sufficient form of that validation.

\section{A question on quantum ground-state information}\label{sec:question}
The tree lower bound uses a classical conditional factorization to place
information at the physical boundary. A corresponding question for local
quantum Hamiltonians concerns von Neumann entropy~\cite{Hastings1D,AAG}. This choice of entropy
is material: uniformly gapped examples can have volume-order R\'enyi
entropy of every fixed order below one while satisfying a von Neumann
area law~\cite{Kuwahara2026}.

\begin{research}[A three-dimensional area law]\label{index:research-17002}\label{que:3d-area-law}
Fix an on-site dimension $q_0$, an interaction range $R$, a local strength
bound $J_0$, and a spectral gap $\gamma>0$. For every finite induced
subgraph $\Lambda\subset\mathbb Z^3$, let
$H_\Lambda=\sum_Xh_X$ have $\operatorname{diam}_\Lambda(X)\le R$ and
$\sup_{v\in\Lambda}\sum_{X\ni v}\|h_X\|\le J_0$. Assume its ground state
$\Omega_\Lambda$ is unique and the gap above it is at least $\gamma$.
Is there a constant $C=C(q_0,R,J_0,\gamma)$ such that every
$A\subseteq\Lambda$ satisfies
\[
 -\operatorname{tr}(\rho_A\log\rho_A)
 \le C|\partial_\Lambda A|,
 \qquad
 \rho_A=\operatorname{tr}_{\Lambda\setminus A}
                 |\Omega_\Lambda\rangle\langle\Omega_\Lambda|,
\]
where $\partial_\Lambda A$ consists of the nearest-neighbor edges crossing
the cut? The constant must be independent of both the volume and the shape
of the region, with the gap assumed only for the full Hamiltonian.
\end{research}

\end{document}